\documentclass[12pt]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Which orthomodular lattices embed into Hilbert lattices?},pdfauthor={Zhenyu Sun}}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newcommand{\HH}{\mathcal H}
\newcommand{\CL}{\mathcal C}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\NN}{\mathbb N}
\newcommand{\LL}{\mathsf L}
\newcommand{\rep}{\mathsf{Hilb}}
\newcommand{\hor}{\mathbin{\boxplus}}
\newcommand{\boldsig}{\boldsymbol{\Sigma}^{1}_{1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\pr}{pr}
\newcommand{\doi}[1]{\textsc{doi}: \href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arx}[1]{\mbox{arXiv: \href{https://arxiv.org/abs/#1}{\nolinkurl{#1}}}}

\title{Which orthomodular lattices embed\\into Hilbert lattices?}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\begin{abstract}
An assignment of projections can preserve orthogonal sums and still introduce unwanted intersections. We characterize Hilbert representability of orthomodular lattices by separating families of word moments satisfying projection identities, positive semidefiniteness and decay tests for zero meets. For finite lattices, imposing uniform exponential decay characterizes finite-dimensional representability.

We construct embeddings for atomic lattices with at most countably many atoms and a private atom in each block of atoms. This includes all chains and all loops of length at least five in the sense of Harding and Wang. We also characterize representable horizontal sums and obtain a sharp bound of continuum many factors of size greater than two in a separable model.

For a formally real field~$F$ and finite~$d\ge3$, every representation of the subspace lattice of~$F^d$ with its standard dot product is an orthogonal sum of changes of scalars into rings of real measurable functions modulo null sets. We use this description to prove that Hilbert representability of countable orthomodular lattices is complete analytic even for modular lattices of height three, and separately for three-generated modular lattices.
\end{abstract}

\tableofcontents

\section{Introduction}

Let~$\CL(H)$ consist of the closed subspaces of a complex Hilbert space~$H$, with intersection, closed linear span and orthogonal complement as operations. Which orthomodular lattices occur as subalgebras of some~$\CL(H)$? Harding and Wang pose this problem in~\cite[Section~5, Problem~7]{HW} and single out two families of small examples, chains and loops of Boolean blocks. We follow the numbering of their arXiv version.

Suppose~$a\wedge b=0$, and write~$P_a,P_b$ for the projections onto the proposed images. Requiring~$P_aP_b=0$ would force orthogonality. Even a fixed pair with trivial intersection can have unit vectors in its two ranges arbitrarily close to one another. The exact condition is
\begin{equation*}
 (P_aP_bP_a)^n\xrightarrow{\mathrm{strongly}}0
       \qquad\text{when }a\wedge b=0\,.
\end{equation*}
Theorem~\ref{t:word} replaces these operators by scalar moments on words. The crucial point is where to test the limit. A vector may miss an extra intersection that becomes visible after just one projection. Testing all word translates suffices because they span a dense subspace in the cyclic summand constructed from each moment function. For countable lattices the criterion becomes a tree of finite rational linear programs.

\paragraph{Constructing representations.}
In the chains and loops a source atom can be represented by an infinite-dimensional subspace. This freedom lets us impose prescribed orthogonalities while making sums dense. Theorem~\ref{t:private} uses a graph Laplacian to do both at once. For horizontal sums the requirement is different. Every proper image of one factor must meet every proper image of another trivially. Theorem~\ref{t:sum} achieves this by unitary rotations and gives a sharp cardinal bound. In particular two copies of the Lebesgue measure algebra have a separable model, answering the question in~\cite[Remark~5.3]{HW}.

\paragraph{Obstructions and complexity.}
For the lattice of subspaces of~$F^d$ with its standard dot product, the images of lines record scalar arithmetic. Theorem~\ref{t:field} recovers that arithmetic from bounded entries of graph projections. For countable formally real~$F$ and~$d\ge3$ the only obstruction is failure of~$F$ to embed into~$\RR$. We encode a branch through a tree by such an embedding. This proves complete analytic complexity already at height three (Theorem~\ref{t:analytic}). To bound the number of generators we encode all the scalars in a single weighted shift and recover them by lattice terms (Theorem~\ref{t:gen}).

Section~\ref{s:finite} returns to finite lattices. A finite-dimensional model exists exactly when one can choose moments positive on all nonzero letters with uniform exponential decay. Deciding representability with no dimension bound remains a separate question.

\paragraph{Conventions.}
An orthomodular lattice is a bounded lattice with an order-reversing involution~$a\mapsto a^\perp$ satisfying~$a\wedge a^\perp=0$ and the orthomodular law
\begin{equation*}
 a\le b\quad\Longrightarrow\quad b=a\vee(b\wedge a^\perp)\,.
\end{equation*}
We write~$a\perp b$ for~$a\le b^\perp$. Throughout, $L$ is such a lattice with~$0\ne1$. A \emph{representation} is an injective homomorphism~$L\to\CL(H)$ preserving~$0,1,{}^\perp,\wedge,\vee$. Write~$L\in\rep$ when one exists. No rank condition is imposed on atoms, and only finitary operations are required unless stated otherwise. The one-element lattice corresponds to~$H=0$. We take inner products linear in the second variable. Real models may be complexified, since complexification preserves intersections and orthocomplements.

A homomorphism that separates zero is injective. Indeed, if~$a\nleq b$ and~$d=a\wedge b$, then~$a\wedge d^\perp\ne0$ by orthomodularity. If the image of~$a$ were contained in that of~$b$, this nonzero element would have zero image. We use this observation repeatedly.

\section{Word moments and intersections}\label{s:words}

A state on~$L$ is a function~$s:L\to[0,1]$ with~$s(1)=1$ that is additive on orthogonal pairs. In a representation, $s(a)=\|P_a\xi\|^2$ is the state of a unit vector~$\xi$. The following extension records the effect of successive projections. Write~$W=L^{<\omega}$ for the monoid of finite words, with empty word~$\epsilon$ and reversal~$w\mapsto w^*$. We identify each letter with its one-letter word, so that~$1$ and~$\epsilon$ are distinct. A join in parentheses denotes a single letter.

\begin{defn}\label{d:moment}
A function~$m:W\to[-1,1]$ is \emph{admissible} if for all words~$u,v,w$, including the empty word, and all finite lists~$w_1,\ldots,w_r$ it satisfies
\begin{align}
 &m(\epsilon)=1,\qquad m(w^*)=m(w),\qquad
       [m(w_i^*w_j)]_{i,j=1}^r\succeq0\,,\label{e:psd}\\
 &m(u0v)=0,\qquad m(u1v)=m(uv),\qquad m(uaav)=m(uav)\,,\label{e:id}\\
 &m(u(a\vee b)v)=m(uav)+m(ubv) &&(a\perp b)\,,\label{e:add}\\
 &\inf_{n\ge1}m\big(w^*(aba)^n w\big)=0 &&(a\wedge b=0)\,.\label{e:decay}
\end{align}
\end{defn}

The last condition distinguishes a zero meet from orthogonality. Two lines at an angle strictly between~$0$ and~$\pi/2$ have zero meet, yet their projection product is nonzero. If the angle is~$\theta$, the compression of one projection to the other line is multiplication by~$\cos^2\theta$. Its powers tend to zero. In infinite dimension the convergence we need is strong convergence.

\begin{thm}[Word criterion]\label{t:word}
For an orthomodular lattice~$L$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $L\in\rep$.
\item For each~$c\ne0$ there is an admissible~$m_c$ with~$m_c(c)=1$.
\item There is a family of admissible functions such that for each~$c\ne0$ some member satisfies~$m(c)>0$.
\end{enumerate}
A representation, if one exists, can be chosen of Hilbert dimension at most~$\max(\aleph_0,|L|)$. For countable~$L$ a single admissible function positive on all nonzero letters suffices and is necessary.
\end{thm}

\begin{proof}
For orthogonal projections~$P,Q$, the positive contraction~$PQP$ satisfies
\begin{equation}\label{e:strong}
 (PQP)^n\xrightarrow{\mathrm{strongly}} P_{\ran P\cap\ran Q}\,.
\end{equation}
Indeed, a fixed vector attains equality throughout~$\|PQP x\|\le\|QP x\|\le\|Px\|\le\|x\|$, so both projections fix it. Now apply the spectral theorem to the pointwise limit of~$t^n$ on~$[0,1]$.

Given a representation, write~$P_a$ for the projection onto the image of~$a$ and~$P_w$ for the product in word order, with~$P_\epsilon=I$. Choose a unit vector~$\xi\in\ran P_c$ and set~$m_c(w)=\operatorname{Re}\ip{\xi}{P_w\xi}$. The matrix in~\eqref{e:psd} is a real Gram matrix. Projection identities give~\eqref{e:id} and~\eqref{e:add}, and~\eqref{e:strong} applied to~$P_w\xi$ gives~\eqref{e:decay}. This proves (i) implies (ii), and (ii) gives (iii).

Conversely, fix a member~$m$ of the family in (iii). Equip the real vector space with basis~$W$ with the positive semidefinite form~$\ip{u}{v}=m(u^*v)$. Prefixing by~$a$ defines a symmetric map~$T_a$. By~\eqref{e:id},
\begin{equation*}
 \|T_a f\|^2=\ip{f}{T_a f}\le\|f\|\,\|T_a f\|\,.
\end{equation*}
Thus~$T_a$ preserves the null space and extends to a contraction~$P_a$ on the Hilbert completion of the quotient. The contexts~$u,v$ in~\eqref{e:id} and~\eqref{e:add} test every matrix coefficient on the spanning words. They give~$P_a^2=P_a$, $P_0=0$, $P_1=I$ and~$P_{a\vee b}=P_a+P_b$ for~$a\perp b$. In particular~$P_{a^\perp}=I-P_a$. If~$P+Q$ is a projection, compressing~$(P+Q)^2=P+Q$ by~$P$ gives~$2PQP=0$, so~$QP=0$. The orthomodular law therefore gives~$P_a\le P_b$ whenever~$a\le b$.

Let~$\xi=[\epsilon]$. So far we have used only~\eqref{e:psd}--\eqref{e:add}. Set~$T=P_aP_bP_a$. The spectral theorem and~\eqref{e:strong} give
\begin{equation*}
 m\big(w^*(aba)^n w\big)
 =\ip{P_w\xi}{T^n P_w\xi}
 \ \downarrow\ \big\|P_{\ran P_a\cap\ran P_b}P_w\xi\big\|^2\,.
\end{equation*}
When~$a\wedge b=0$, condition~\eqref{e:decay} says that this limit vanishes for every~$w$. Since the vectors~$P_w\xi=[w]$ span a dense subspace, the intersection projection is zero.

For general~$a,b$, set~$d=a\wedge b$ and~$u=a\wedge d^\perp$. Then~$u\wedge b=0$, $P_a=P_d+P_u$ and~$P_d\le P_b$. If~$x$ belongs to both ranges, $x-P_dx$ lies in~$\ran P_u\cap\ran P_b$, so~$x=P_dx$. This proves preservation of meets. Orthocomplements give joins.

For each~$c\ne0$ choose a summand with~$m(c)=\|P_c\xi\|^2>0$. Hilbert direct sums preserve intersections and orthocomplements coordinatewise. The sum separates zero, hence is injective, and complexification gives the required representation. The number of words in each summand and the number of summands are both at most~$\max(\aleph_0,|L|)$. For countable~$L$, a convex combination of the~$m_c$ with all weights positive satisfies~\eqref{e:decay} by dominated convergence.
\end{proof}

\paragraph{Why test every word?}
Consider three four-element Boolean algebras with common bounds and mixed meets and joins equal to~$0$ and~$1$ on proper nonzero elements. Assign to one atom in each pair the respective plane in~$\RR^4$
\begin{equation*}
 X=\spn(e_1,e_2),\quad Y=\spn(e_1,e_2+e_3),\quad
 Z=\spn(e_1+e_3,e_2+e_4)\,,
\end{equation*}
and assign the perpendicular planes to their partners. The vector~$\xi=(e_2+2e_3)/\sqrt5$ gives moments satisfying~\eqref{e:psd}--\eqref{e:add} and positive on every nonzero letter. The only nonzero mixed intersections are~$X\cap Y=\RR e_1$ and~$X^\perp\cap Y^\perp=\RR e_4$. Both are perpendicular to~$\xi$, so the empty word passes every decay test. But~$P_Z\xi$ has an~$e_1$ component of size~$1/\sqrt5$, and the corresponding limit for~$X,Y$ is~$1/5$.

\subsection{A tree of rational linear programs}

Fix~$c\ne0$. Let~$B_c$ consist of~\eqref{e:psd}--\eqref{e:add}, the bounds on the coordinates and~$m(c)=1$. Express the matrix condition by the rational linear inequalities
\begin{equation*}
 \sum_{i,j} q_i q_j\,m(w_i^*w_j)\ge0\qquad(q_1,\ldots,q_r\in\QQ)\,.
\end{equation*}
Continuity in the coefficients makes these tests exact. A request~$r=(a,b,w,k)$ consists of a zero-meet pair, a word and a positive integer. Write~$D(r,n)$ for the inequality~$m(w^*(aba)^n w)\le 1/k$.

\begin{cor}[A discrete test]\label{c:lp}
A lattice~$L$ belongs to~$\rep$ if and only if for each~$c\ne0$ there is a choice of positive integers~$N_c(r)$ such that every finite subsystem of
\begin{equation}\label{e:lp}
 B_c\ \cup\ \{D(r,N_c(r)):r\text{ a request}\}
\end{equation}
is feasible over~$\QQ$. For countable~$L$ this is equivalent to the existence of a branch through a single tree recursive in the operation tables.
\end{cor}

\begin{proof}
Choose the exponents using~\eqref{e:decay}. Every finite subsystem defines a nonempty rational polyhedron, hence has a rational point. Conversely, include the bounds on all coordinates that occur in a given finite subsystem. These bounds belong to~$B_c$, so the enlarged subsystem is feasible. Extending its solution by zero on unused coordinates proves the finite intersection property in~$[-1,1]^W$. With the exponents fixed, every constraint is closed. Compactness gives a common real solution. The projection construction using only~\eqref{e:psd}--\eqref{e:add} shows that all tested moments are nonnegative. The bounds for every~$k$ give~\eqref{e:decay}.

For countable~$L$, use separate variables for each~$c$. Enumerate all base constraints and all pairs~$(c,r)$. Denote the resulting tree by~$\mathscr P(L)$. A node of length~$s$ prescribes the exponents for the first~$s$ pairs. Require feasibility of their inequalities together with the first~$s$ base constraints and bounds on every coordinate used. These tests are inherited by initial segments. Rational elimination decides each test, and a branch fixes the exponents consistently. Every finite collection of constraints with these choices occurs together at some stage.
\end{proof}

The order of the quantifiers in~\eqref{e:lp} matters. A fresh choice of exponents at every finite stage might give arbitrarily long nodes in a tree with no infinite branch. One can instead delete terminal nodes, taking intersections at limit stages. A countable tree stabilizes at a countable stage, and its root survives precisely when there is a branch. Corollary~\ref{c:rank} will show why no countable stage suffices uniformly.

\section{Atomic lattices and private atoms}\label{s:atomic}

In an atomic lattice every nonzero element dominates an atom. Call a maximal pairwise orthogonal family of atoms a \emph{block of atoms}. An atom~$b$ is \emph{private} to a block~$B$ if every atom orthogonal to~$b$ belongs to~$B$ and~$b\in B$. Equivalently, $B$ is the unique block containing~$b$, since each orthogonal pair extends to a maximal family.

\begin{thm}\label{t:private}
Let~$L$ be atomic with at most countably many atoms. If each block of atoms has a private atom, then~$L$ embeds into~$\CL(\ell^2)$ preserving all existing suprema and infima. The images of all atoms can be taken infinite-dimensional.
\end{thm}

For a set~$S$ of atoms let~$D(S)$ be the set of atoms orthogonal to every member of~$S$. Join two distinct vertices of~$S$ by an edge when they are \emph{not} orthogonal. If~$S$ is finite and this graph is disconnected, its components are mutually orthogonal, so we can treat their joins separately. For a connected set the graph Laplacian lets us correct unwanted inner products while changing the sum of the vectors as little as we wish.

\begin{lem}[Finite extension]\label{l:gram}
In an infinite-dimensional real Hilbert space let a finite linearly independent list of vectors be labelled by atoms, allowing repeated labels. Vectors with orthogonal labels are orthogonal. Denote by~$V_A$ the span of old vectors with labels in~$A$. Given a finite nonempty connected~$S$, a vector~$h$ and~$\delta>0$, one can append vectors~$u_s$ labelled by~$s\in S$, retaining both properties and satisfying
\begin{equation*}
 \dist\Big(h,V_{D(S)}+\spn\{u_s:s\in S\}\Big)<\delta\,.
\end{equation*}
\end{lem}

\begin{proof}
Put~$N_s=V_{D(\{s\})}$. Independence of the old list gives~$\bigcap_s N_s=V_{D(S)}$. As each~$N_s$ lies in the finite-dimensional old span, $\sum_s N_s^\perp=(\bigcap_s N_s)^\perp$ without taking a closure. Indeed, all the summands contain the orthogonal complement of the old span. Choose~$f_s\in N_s^\perp$ with sum~$h-P_{V_{D(S)}}h$.

For distinct~$s,t$ put~$B_{st}=(e_s-e_t)(e_s-e_t)^{\mathsf T}$ in the standard basis of~$\RR^S$. Form the matrix, summing over unordered pairs,
\begin{equation*}
 G=\sum_{s\perp t}\ip{f_s}{f_t}B_{st}
       +C\sum_{s\not\perp t}B_{st}\,.
\end{equation*}
Both sums annihilate constants. The second sum before multiplication by~$C$ is positive definite on their orthogonal complement, since its quadratic form is the sum of squared differences across the edges of a connected graph. Hence~$G\succeq0$ for large~$C$, also when~$S$ is a singleton.

Choose~$\eta>0$ with~$|S|\eta<\delta^2$. Realize~$G+\eta I$ as the Gram matrix of vectors~$g_s$ perpendicular to the old span and to every~$f_t$. These vectors are independent and satisfy
\begin{equation*}
 \Big\|\sum_s g_s\Big\|^2=|S|\eta,\qquad
 \ip{g_s}{g_t}=-\ip{f_s}{f_t}\quad(s\perp t)\,.
\end{equation*}
Thus~$u_s=f_s+g_s$ have the required orthogonalities and approximation. Projecting any linear dependence onto the span of the~$g_s$ first eliminates all new coefficients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:private}]
In real~$\ell^2$ start with the empty list. Apply Lemma~\ref{l:gram} successively to all triples~$(S,h,k)$ with~$S$ finite, nonempty and connected, $h$ in a fixed countable dense set and~$k$ a positive integer, using~$\delta=1/k$. Every approximation persists. Let~$M_a$ be the closed span of the vectors labelled by~$a$, and let~$M(A)$ be the closed span of all~$M_a$ with~$a\in A$. Each singleton occurs infinitely often, so independence gives~$\dim M_a=\infty$.

For every such~$S$ the approximation gives a dense sum of two orthogonal closed subspaces. In particular, for a private atom~$b\in B$ we have~$D(\{b\})=B\setminus\{b\}$. Consequently
\begin{equation}\label{e:atomic}
 M(S)=M(D(S))^\perp,\qquad H=\bigoplus_{a\in B}M_a
      \quad\text{for every block }B\,.
\end{equation}
This use of singletons is the only place where privacy enters.

Set~$F(p)=M(\{a:a\le p\})$. Choose a maximal orthogonal family~$A_p$ of atoms below~$p$. It has supremum~$p$. Indeed, if an upper bound~$q$ failed to dominate~$p$, an atom below~$p\wedge(p\wedge q)^\perp\ne0$ would extend~$A_p$. Hence~$A_p\cup A_{p^\perp}$ is a block. The orthogonal spaces~$F(p),F(p^\perp)$ contain the two parts of the decomposition in~\eqref{e:atomic}, so~$F(p)=M(A_p)$ and~$F(p^\perp)=F(p)^\perp$.

Now let~$(p_i)$ be an orthogonal family with supremum~$p$. If an atom were orthogonal to every~$A_{p_i}$, its orthocomplement would dominate each~$p_i$ and hence~$p$. The atom would lie below~$p^\perp$, so it could not also be orthogonal to all of~$A_{p^\perp}$. Thus these families together form a block. Applying~\eqref{e:atomic} proves preservation of existing orthogonal joins.

For finite connected~$S$, the atoms below~$(\bigvee S)^\perp$ are exactly~$D(S)$. Thus~\eqref{e:atomic} gives~$M(S)=F(\bigvee S)$. Taking the orthogonal join over connected components proves the same equality for every finite~$S$.

An increasing sequence with a supremum has the same supremum as its orthogonal differences~$p_1,p_{n+1}\wedge p_n^\perp$ for~$n\ge1$. Hence~$F$ preserves its supremum. For any family with supremum~$p$, collect the atoms below its members. They have supremum~$p$ by the preceding maximality argument. Exhaust this countable set by increasing finite subsets. The finite-set equality and preservation of increasing suprema give the asserted join formula. Complements give infima, and the nonzero~$M_a$ separate zero. Complexification preserves these operations.
\end{proof}

\subsection{Chains and loops}

\begin{cor}\label{c:loops}
Let~$G$ be a nonempty countable simple graph without isolated vertices or cycles of length three or four. Add one private point to each edge to form a triple. The resulting height-three lattice embeds into~$\CL(\ell^2)$, and it embeds in finite dimension exactly when~$G$ is a star.

In particular, all~$n$-chains for~$n\ge1$ and all~$n$-loops for~$n\ge5$ of Harding and Wang~\cite[Definition~5.1]{HW} embed into~$\CL(\ell^2)$. Among these lattices precisely the one- and two-block chains admit a finite-dimensional representation.
\end{cor}

\begin{proof}
Use the triples~$\{u,p_e,v\}$ for edges~$e=\{u,v\}$, with a different~$p_e$ for each edge. In addition to the bounds, the elements are the atoms (vertices and private points) and their formal coatoms. Declare~$a\le b^\perp$ for atoms exactly when they are distinct and share a triple. Two distinct atoms have at most one common orthogonal neighbour. Two adjacent vertices have only their private point in common as a neighbour, since there are no triangles. Two nonadjacent vertices with two common neighbours would give a quadrangle. A private point has just the two endpoints of its edge as neighbours. No other atom is adjacent to both, since the graph is simple and triangle-free. The join of two distinct atoms is the coatom of the common neighbour when one exists and~$1$ otherwise. Duality gives the meets. If~$a<b^\perp$, the third atom of the triple is~$a^\perp\wedge b^\perp$, giving the orthomodular law. The triples are exactly the blocks, with~$p_e$ private. Theorem~\ref{t:private} applies.

Suppose there are disjoint edges with private atoms~$x,y$. Then~$x\vee y=1$. For an endpoint~$v$ of the first edge put~$z=v^\perp$. We have~$x<z$ and~$y\wedge z=0$, whence
\begin{equation*}
 x\vee(y\wedge z)=x<z=(x\vee y)\wedge z\,.
\end{equation*}
This violates modularity, which holds in finite dimension. If every two edges meet, the absence of triangles forces all edges to share a vertex. Represent this centre by a line in~$\CC^3$ and assign to the other two atoms of each triple a pair of perpendicular lines in the orthogonal plane, using a different pair for each edge. Their incidences give exactly the stated operations. Paths and cycles give the asserted chains and loops.
\end{proof}

Return to two disjoint edges. Write~$X,Y,Z$ for the images of~$x,y,z$. The sum~$X+Y$ is dense. If it were closed, every~$z_0\in Z$ would be~$x_0+y_0$, with~$y_0=z_0-x_0\in Y\cap Z=0$. This contradicts~$X\subsetneq Z$. The dimension argument in~\cite[Theorem~II.12]{PMMF} uses the fact that two ambient atoms span a plane. A source atom is minimal in the image lattice and can have infinite rank. Here the nonclosed sum is precisely what allows the modular identity to fail.

\section{Horizontal sums}\label{s:sum}

The horizontal sum~$\boxplus_{i\in I}L_i$ identifies the bounds and sets the meet and join of proper nonzero elements from distinct factors equal to~$0$ and~$1$, respectively. Two-element factors contribute no new elements. A representation has a \emph{strictly positive vector state} if it has a unit vector~$\xi$ with~$P_a\xi\ne0$ for every~$a\ne0$. By Theorem~\ref{t:word} and its cyclic construction, a lattice admits such a representation exactly when it has a single admissible function positive on all nonzero letters.

\begin{thm}[Horizontal sums]\label{t:sum}
Suppose~$|I|\ge2$ and~$|L_i|>2$ for every~$i$. The horizontal sum belongs to~$\rep$ exactly when every factor has a representation with a strictly positive vector state.

More precisely, for an infinite cardinal~$\kappa$, the sum embeds into~$\CL(\ell^2(\kappa))$ if and only if~$|I|\le\kappa^{\aleph_0}$ and each factor has such a representation of dimension at most~$\kappa$. In particular, the sum is separably representable exactly when every factor is separably representable and~$|I|\le 2^{\aleph_0}$.
\end{thm}

A unit vector in a proper image from one factor tests every nonzero projection from any other factor. For the converse we use a sequence of small rotations. To make two images intersect trivially we approximate every vector in a dense span by differences of vectors in their orthogonal complements. Each pair of factors needs its own separation only along a subsequence, which accounts for the exponent~$\aleph_0$.

\begin{proof}
Fix a representation of the sum and a factor~$L_i$. A unit vector from a proper nonzero image in another factor cannot belong to the image of~$a^\perp$ for any~$0\ne a\in L_i$. It therefore gives the required state. Choosing one such vector from each factor gives distinct vectors. Each vector of~$\ell^2(\kappa)$ has countable support, so there are at most~$\kappa^{\aleph_0}$ choices in total.

\emph{Separating the indices.}
Assume the conditions for~$\kappa$. By taking direct sums of copies of each representation and making a unitary identification, we may use the same space~$\ell^2(\kappa)$ with the same distinguished vector~$e=\delta_0$ for every factor. Choose distinct sequences~$c_i\in\kappa^\NN$. Any two differ at some coordinate~$d$.

Let~$\Sigma$ be the set of functions~$\kappa\to\kappa$ with finite support, using~$0$ as the default value. Set~$K=\ell^2(\Sigma)$ and~$w=\delta_{\mathbf0}$. Then~$\dim K=\kappa$. Splitting off any coordinate~$\gamma$ identifies~$K$ with~$\ell^2(\kappa)\otimes K_{\mathrm{rest}}$, with~$w=e\otimes w_{\mathrm{rest}}$. Two distinct coordinates likewise give two separate tensor factors.

Take~$E=\bigoplus_{\gamma<\kappa}E_\gamma$ with~$\dim E_\gamma=\kappa$ and form
\begin{equation*}
 \HH=\bigoplus_{l\ge1} M_l,\qquad M_l=K\otimes E,\qquad \dim\HH=\kappa\,.
\end{equation*}
Assign to each copy a digit~$d(l)\in\NN$ so that each digit occurs infinitely often. In copy~$l$ let~$L_i$ act on coordinate~$c_i(d(l))$ of~$K$, with the identity on the remaining factors. For fixed~$i$ the direct sum is an amplification of its given representation. Its projections will be conjugated by a single unitary~$U_i$.

\emph{Rotations.}
Choose a sequence~$(k_n,d_n)_{n\ge1}$ visiting each pair of a positive copy index and a digit infinitely often. Choose~$l_n$ with~$d(l_n)=d_n$, different from~$k_n$ and from every earlier source or target. For each~$\gamma<\kappa$ take a surjective isometry
\begin{equation*}
 J_{\gamma,n}:M_{k_n}\longrightarrow(\CC w\otimes E_\gamma)_{l_n}\,.
\end{equation*}
Rotate these two subspaces through~$\theta_n=2^{-n^2}$, fixing their orthogonal complement. Choose the sign so that~$R_{\gamma,n}J_{\gamma,n}x=\cos(\theta_n)J_{\gamma,n}x+\sin(\theta_n)x$. For factor~$i$ use~$R_{c_i(d_n),n}$ at stage~$n$, multiplying on the left. The successive products~$U_{i,n}$ converge in norm to a unitary~$U_i$ with
\begin{equation}\label{e:tail}
 \|U_i-U_{i,n}\|\le\sum_{r>n}\theta_r=o(\sin\theta_n)\,.
\end{equation}

\emph{Mixed intersections.}
Let~$P,Q$ represent proper nonzero elements of~$L_i,L_j$ before conjugation, where~$i\ne j$. Choose~$d$ with~$\gamma=c_i(d)\ne c_j(d)=\beta$. In every copy of digit~$d$ the projections act on distinct coordinates. In~$w$, replace the two copies of~$e$ in those coordinates by their normalized projections onto the respective complementary ranges. The resulting vector~$z\in K$ is well defined by strict positivity and~$\alpha=\ip{w}{z}>0$.

Fix a unit vector~$x\in M_k$ and restrict to stages~$(k_n,d_n)=(k,d)$. Write~$J_{\gamma,n}x=w\otimes h_n$ in copy~$l_n$, where~$h_n\in E_\gamma$ is a unit vector. In the same copy put~$y_n=z\otimes h_n$. Then~$y_n\in\ker P\cap\ker Q$. All earlier rotations fix the copy. At stage~$n$ the rotation for~$j$ fixes~$y_n$ because~$E_\gamma\perp E_\beta$, whereas the component rotated for~$i$ is~$\alpha J_{\gamma,n}x$. Hence
\begin{equation*}
 U_{i,n}y_n-U_{j,n}y_n
 =\alpha\big(\sin(\theta_n)x+(\cos(\theta_n)-1)J_{\gamma,n}x\big)\,.
\end{equation*}
The difference~$U_i y_n-U_j y_n$ belongs to~$(U_i\ran P\cap U_j\ran Q)^\perp$. By~\eqref{e:tail} the error after rescaling satisfies
\begin{equation*}
 \left\|\frac{U_i y_n-U_j y_n}{\alpha\sin\theta_n}-x\right\|
 \le \frac{2\sum_{r>n}\theta_r}{\alpha\sin\theta_n}
     +\tan(\theta_n/2)\longrightarrow0\,.
\end{equation*}
We fixed the two projections and the separating digit before choosing the subsequence. Thus~$\alpha>0$ is fixed, and no uniform lower bound over pairs is needed. The closed orthogonal complement contains every~$M_k$, so the mixed intersection is zero. Apply the same argument to the complements to obtain all mixed joins. The resulting homomorphism separates zero.

For unrestricted dimension take~$\kappa$ large enough for the factors and their index set. Finally, any separable representation acquires a strictly positive vector state after countable amplification. Use a dense sequence of unit vectors in its summands with strictly positive square-summable weights of squared sum one. This proves the assertion about separability.
\end{proof}

\subsection{Boolean factors and the Lebesgue measure algebra}

\begin{cor}\label{c:bool}
For at least two Boolean factors of size greater than two, the horizontal sum is representable if and only if each factor admits a strictly positive finitely additive probability. In particular, the horizontal sum of any family of at most continuum many copies of the Lebesgue measure algebra is separably representable.
\end{cor}

\begin{proof}
A strictly positive vector state gives such a probability. Conversely, on simple functions of a Boolean algebra set~$\ip{1_a}{1_b}=\mu(a\wedge b)$. Refining a finite family to a Boolean partition gives a positive semidefinite form. After quotienting by null vectors and completing, multiplication by indicators gives commuting projections with product equal to the projection for the meet. The constant function~$1$ witnesses strict positivity. For Lebesgue sets on~$\RR$ modulo null sets use the equivalent probability~$e^{-|x|}\,dx/2$. The corresponding~$L^2$ space is separable, so Theorem~\ref{t:sum} applies.
\end{proof}

For the two copies asked about in~\cite[Remark~5.3]{HW} there is also a direct Fourier construction. Identify the measure algebra with that of the circle~$\mathbb T$ by a smooth change of variable with smooth inverse from~$\RR$ onto an open interval of length one. On~$L^2(\mathbb T^2)$ use functions supported in~$A\times\mathbb T$ for the first copy. For the second use functions~$f$ for which~$Uf$ is supported in~$\mathbb T\times B$, where~$U$ is the unitary Fourier multiplier
\begin{equation*}
 \widehat{Uf}(k)=\exp\!\big(i e^{-|k|^2}\big)\widehat f(k)
       \qquad(k\in\mathbb Z^2)\,.
\end{equation*}
The useful feature is that~$U-I$ is both injective and smoothing. Each multiplier of~$U-I$ is nonzero and has modulus at most~$e^{-|k|^2}$. Thus~$(U-I)f$ extends to an entire periodic function of two variables by locally uniform absolute convergence. If~$f$ lies in both indicated ranges with~$A,B$ proper modulo null sets, then~$(U-I)f$ vanishes almost everywhere on~$A^c\times B^c$. By Fubini, for almost every second coordinate in~$B^c$ the first-variable function vanishes on a set of positive measure, hence identically. One-variable uniqueness in the second coordinate now gives~$(U-I)f=0$ everywhere. Thus~$f=0$. Taking complements proves the mixed joins.

\subsection{An obstruction to infinitary definability}

\begin{cor}\label{c:logic}
Across all cardinalities, no theory of~$L_{\infty,\omega}$ in the orthomodular lattice signature defines~$\rep$. A nonrepresentable lattice may have every countable subalgebra representable.
\end{cor}

\begin{proof}
For infinite~$X$ put~$B_X=\mathcal P(X)\hor 2^2$, with~$2^2$ the four-element Boolean algebra. By Corollary~\ref{c:bool}, $B_X$ is representable exactly when~$X$ is countable. Indeed, at most~$n$ singletons can have mass at least~$1/n$, and on a countable set one can assign positive summable weights. Every countable subalgebra lies in~$A\hor 2^2$ for some countable Boolean subalgebra~$A$ of~$\mathcal P(X)$. Enlarge~$A$ by a singleton if it has only two elements. Choose a point of each nonempty member of~$A$ and distribute positive weights of total mass one over the chosen points. This gives the strictly positive probability required by Corollary~\ref{c:bool}.

For infinite~$X,Y$, match finite Boolean subalgebras of their power sets by bijections of the cells preserving each finite size and matching infinite cells to infinite cells. Adding a subset splits each cell into two parts. A matching split is possible on either side, including when both parts are infinite. Extend the maps by the identity on~$2^2$. Induction on formulas, using extension for a quantified variable and arbitrary conjunctions at the Boolean step, gives~$B_X\equiv_{\infty,\omega}B_Y$. Take~$X$ countable and~$Y$ uncountable.
\end{proof}

\section{Representations over a field}\label{s:field}

Let~$F$ be a formally real field, so that~$-1$ is not a sum of squares. The standard dot product on~$F^d$ is anisotropic and gives an orthocomplementation on its lattice~$\LL_d(F)$ of linear subspaces. Write~$L^0(\Omega,\mu;\RR)$ for the ring of real measurable functions modulo almost everywhere equality on a probability space.

A unital embedding~$\varphi:F\to L^0(\Omega,\mu;\RR)$ gives a natural candidate for a representation. For a basis matrix~$B$ of~$V\le F^d$ apply~$\varphi$ entrywise to the projection
\begin{equation}\label{e:change}
 P_V=B(B^{\mathsf T}B)^{-1}B^{\mathsf T},\qquad P_0=0\,,
\end{equation}
and take the range of the resulting multiplication operator on~$L^2(\Omega,\mu;\CC^d)$. Call this a \emph{change of scalars}.

\begin{thm}[Measurable scalars]\label{t:field}
For every formally real field~$F$ and finite~$d\ge3$, the lattice~$\LL_d(F)$ belongs to~$\rep$ if and only if~$F$ embeds as a unital ring into~$L^0(\Omega,\mu;\RR)$ for some probability space. Every representation is unitarily equivalent to an orthogonal direct sum of changes of scalars.
\end{thm}

The issue in the converse is visible already on a coordinate plane. A line of slope~$a$ becomes the graph of a closed operator, possibly unbounded. Incidence gives addition and multiplication only on the domains where the operations make sense. We recover the slope from two bounded entries of the projection onto its graph. Those entries belong to a single commutative algebra.

\subsection{Projection fields and coordinate graphs}

\begin{proof}[Proof of Theorem~\ref{t:field}, sufficiency]
A nonzero element of~$F$ maps to a unit, hence to a function nonzero almost everywhere. The matrix in~\eqref{e:change} is independent of the basis and is a real orthogonal projection almost everywhere after substitution. Its operator norm is at most one, even when the substituted basis entries are unbounded. Orthocomplements are preserved by~$P_{V^\perp}=I-P_V$.

Fix~$V,W$. Minors show that substitution preserves the ranks of their basis matrices, the concatenated matrix and a basis matrix for~$V\cap W$ on a common conull set. The latter columns remain in both spans. By the dimension formula they span exactly the intersection. A section lies in both multiplication ranges precisely when both projections fix it almost everywhere, which proves meet preservation. A projection of positive rank acts nontrivially on at least one constant coordinate section. This gives injectivity. Only finitely many identities were needed for each pair~$V,W$.
\end{proof}

Now fix a representation and write~$[v]$ for the image of the line~$Fv$. The coordinate spaces~$H_i=[e_i]$ give an orthogonal decomposition~$H=\bigoplus_{i=1}^d H_i$. For an index set~$J$ put~$H_J=\bigoplus_{i\in J}H_i$. For any closed subspace~$V$ of~$H$ we have
\begin{equation}\label{e:close}
 \overline{\pr_J V}=(V\vee H_J^\perp)\wedge H_J\,,
\end{equation}
since~$V+H_J^\perp=\pr_J V+H_J^\perp$. Thus we can compute the closure of a coordinate projection of an image subspace by a lattice operation in the source.

\begin{lem}\label{l:axes}
The axes can be unitarily identified with a common space~$K$ so that for each~$a\in F$ the subspaces
\begin{equation*}
 G_{ij}(a)=[e_i+a e_j]\subseteq H_i\oplus H_j,\qquad i\ne j\,,
\end{equation*}
in the indicated order of coordinates, are the graphs of the same densely defined self-adjoint operator~$A(a)$ on~$K$. Moreover~$A(0)=0$, $A(1)=I$ and~$A(a^{-1})=A(a)^{-1}$ for~$a\ne0$.
\end{lem}

\begin{proof}
Each~$G_{ij}(a)$ meets~$H_j$ trivially and joins it to the entire coordinate plane. Thus it is the graph of a closed operator with dense domain, by~\eqref{e:close}.

Choose distinct~$i,j,k$ and set~$T=[e_i+e_j+e_k]$. For~$x\in T$ we have~$(x_i,x_j)\in G_{ij}(1)$. Subtracting its projections onto the~$ik$ and~$jk$ planes cancels~$x_k$ and puts~$(x_i,-x_j)$ in
\begin{equation*}
 (G_{ik}(1)\vee G_{jk}(1))\wedge(H_i\vee H_j)=G_{ij}(-1)\,.
\end{equation*}
The two graph spaces are orthogonal, so~$\|x_i\|=\|x_j\|$. Each coordinate map from~$T$ to one of these three axes scales norms by~$1/\sqrt3$. Its range is closed and, by~\eqref{e:close}, dense. Therefore~$G_{ij}(1)$ is the graph of a unitary~$U_{ij}:H_i\to H_j$, and the three coordinates of~$T$ give~$U_{jk}U_{ij}=U_{ik}$. Taking~$K=H_1$ and identifying the other axes by~$U_{1i}$ makes every~$U_{ij}$ the identity.

The~$j,k$ coordinates of each vector in~$[e_i+a e_j+a e_k]$ now agree. Projecting onto the~$ij$ and~$ik$ planes and taking closures shows that the graphs agree when the output axis changes. Using~$[e_i+e_k+a e_j]$ does the same for the input axis. As~$d\ge3$, these moves connect all ordered pairs. Denote the common operator by~$A(a)$.

For~$x\in\dom A(a)$, in the first three coordinates subtract~$(x,A(a)x,0)$ from~$(x,0,x)$. The difference lies in~$(G_{12}(a)\vee G_{13}(1))\wedge(H_2\vee H_3)=G_{32}(-a)$. Thus~$-A(a)\subseteq A(-a)$, and replacing~$a$ by~$-a$ gives equality. Inside the~$ij$ plane the orthogonal complement of~$G_{ij}(a)$ is~$G_{ji}(-a)$. In~$ij$ order the latter consists of~$(-A(a)y,y)$ for~$y\in\dom A(a)$. The adjoint graph formula gives the same set with~$A(a)^*$ in place of~$A(a)$, proving self-adjointness. The slopes~$0,1$ have the stated operators. For~$a\ne0$, reading~$G_{ij}(a)=G_{ji}(a^{-1})$ in reverse order gives the inverse, including its domain.
\end{proof}

\subsection{Bounded functions of the slope}

\begin{lem}\label{l:arith}
On their natural domains the operators satisfy
\begin{equation}\label{e:arith}
 A(a)+A(b)\subseteq A(a+b),\qquad A(b)A(a)\subseteq A(ba)\,.
\end{equation}
The set~$R$ of~$b\in F$ for which~$A(b)$ is bounded and everywhere defined is a unital subring, and~$A$ is a ring homomorphism on~$R$. In particular~$u_a,v_a$ below belong to~$R$ and give the indicated operators.
\begin{align*}
 u_a&=\frac{1}{1+a^2}, & D_a&=A(u_a)=(I+A(a)^2)^{-1}\,,\\
 v_a&=\frac{a}{1+a^2}, & N_a&=A(v_a)=A(a)(I+A(a)^2)^{-1}\,.
\end{align*}
\end{lem}

\begin{proof}
In three coordinates, for~$x\in\dom A(a)\cap\dom A(b)$ we have
\begin{equation*}
 (x,A(a)x,A(b)x)\in (G_{12}(a)\vee H_3)\wedge(G_{13}(b)\vee H_2)=[(1,a,b)]\,.
\end{equation*}
Add~$(0,A(b)x,-A(b)x)\in G_{23}(-1)$. The resulting vector~$(x,(A(a)+A(b))x,0)$ lies in
\begin{equation*}
 \big([(1,a,b)]\vee G_{23}(-1)\big)\wedge(H_1\vee H_2)=G_{12}(a+b)\,.
\end{equation*}
For multiplication let~$x\in\dom A(a)$ with~$A(a)x\in\dom A(b)$. Then
\begin{equation*}
 (x,A(a)x,A(b)A(a)x)\in (G_{12}(a)\vee H_3)\wedge(H_1\vee G_{23}(b))=[(1,a,ba)]\,.
\end{equation*}
Projecting to the~$13$ plane yields the second inclusion. When both inputs belong to~$R$, the left sides of~\eqref{e:arith} are bounded with full domain, so equality holds. This proves the subring and homomorphism assertions.

By the spectral theorem~$A(a)^2$ and~$I+A(a)^2$ are self-adjoint. Maximality of self-adjoint operators turns the corresponding inclusions into~$A(a^2)=A(a)^2$ and~$A(1+a^2)=I+A(a)^2$. The inverse formula in Lemma~\ref{l:axes} now gives~$D_a$. It is positive, bounded and injective, with range~$\dom(A(a)^2)$. Thus~$A(a)D_a$ has full domain and is bounded by spectral calculus. Its inclusion in~$A(v_a)$ proves the last formula.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{t:field}]
The commuting bounded self-adjoint operators~$A(b)$ for~$b\in R$ generate a unital commutative~$C^*$-algebra~$\mathcal A$. By the Gelfand representation theorem write~$\mathcal A=C(\Omega)$. Decompose~$K$ into an orthogonal direct sum of cyclic subspaces for~$\mathcal A$. Indeed, each cyclic subspace reduces~$\mathcal A$, and the complement of a maximal orthogonal family would supply another cyclic vector if nonzero.

Fix one summand with cyclic unit vector~$\xi$. Its vector state gives a regular probability measure~$\mu$ on~$\Omega$. For~$f\in C(\Omega)$ we have~$\|f\xi\|^2=\int_\Omega |f|^2\,d\mu$. The map~$f\xi\mapsto f$ therefore extends to a unitary onto~$L^2(\Omega,\mu)$ by cyclicity and density of continuous functions. On this summand~$D_a,N_a$ act by multiplication by real functions~$d_a,n_a$.

For each fixed~$a$, positivity and injectivity of~$D_a$ imply~$d_a>0$ almost everywhere. Indeed, the indicator of a zero set of positive measure would give a nonzero kernel vector. Let~$S$ be the multiplicative set generated by the~$u_a$ in~$R$. Sending~$b\in R$ to the class of the Gelfand transform of~$A(b)$ in~$L^0$ takes each element of~$S$ to a unit. Since~$a=v_a/u_a$ for every~$a\in F$, we have~$S^{-1}R=F$. The induced unital map is injective because its domain is a field. Explicitly, it is
\begin{equation*}
 \varphi:F\longrightarrow L^0(\Omega,\mu;\RR),\qquad
 \varphi(a)=n_a/d_a\,.
\end{equation*}

To recover the original representation, the projection onto the graph of~$A(a)$ in its coordinate plane is, by spectral calculus,
\begin{equation}\label{e:graphproj}
 \begin{pmatrix}D_a&N_a\\ N_a&I-D_a\end{pmatrix}
 \quad\longleftrightarrow\quad
 \frac{1}{1+\varphi(a)^2}
 \begin{pmatrix}1&\varphi(a)\\ \varphi(a)&\varphi(a)^2\end{pmatrix}\,.
\end{equation}
Indeed, $A(a)D_a=N_a$ and~$A(a)N_a=I-D_a$ on~$K$. Thus the self-adjoint matrix on the left has range in the graph. For~$x\in\dom A(a)$, spectral calculus also gives~$D_aA(a)x=N_ax$ and~$N_aA(a)x=(I-D_a)x$. The matrix therefore fixes~$(x,A(a)x)$. On the chosen summand, $d_a=1/(1+\varphi(a)^2)$ and~$n_a=\varphi(a)d_a$. The right side of~\eqref{e:graphproj} is exactly the change of scalars on that line.

Finally, normalize a nonzero~$v$ by~$v_i=1$. The equations for its line give
\begin{equation*}
 [v]=\bigwedge_{j\ne i}\left(G_{ij}(v_j)\vee
                        \bigvee_{k\notin\{i,j\}}H_k\right)\,.
\end{equation*}
Every subspace is a finite join of lines, and these operations commute with orthogonal direct sums. The decomposition therefore holds on the entire lattice. At no stage have we intersected conull sets indexed by all of an uncountable field.
\end{proof}

\begin{cor}\label{c:dimfield}
For~$d\ge3$ and~$1\le N<\infty$, the lattice~$\LL_d(F)$ embeds in~$\CL(\CC^N)$ exactly when~$F$ embeds into~$\RR$ and~$d$ divides~$N$. For countable~$F$, the conditions~$\LL_d(F)\in\rep$, $F\hookrightarrow\RR$ and~$\LL_d(F)\hookrightarrow\CL(\CC^d)$ are equivalent.
\end{cor}

\begin{proof}
In finite dimension the axes have equal dimension, so~$d\mid N$. Every~$A(a)$ is then bounded with full domain. A common eigenvector of this commuting self-adjoint family gives a unital embedding into~$\RR$. Conversely use~$N/d$ copies of the scalar extension. If~$F$ is countable, the union of the zero sets of the continuous functions~$d_a$ in one cyclic summand is null. Evaluation of the Gelfand transforms at a single point outside this union gives a homomorphism on~$R$ that extends to~$F$ by localization.
\end{proof}

The field~$\RR(t)$ embeds in~$L^0([0,1];\RR)$ with Lebesgue measure by substituting the coordinate function for~$t$. It cannot embed in~$\RR$, since a unital self-embedding of~$\RR$ preserves order and fixes the rationals, hence fixes every real number. Thus~$\LL_d(\RR(t))$ has a separable representation but no finite-dimensional one.

\begin{cor}\label{c:realclosed}
For a real closed field~$F$ and~$d\ge3$, the lattice~$\LL_d(F)$ is representable exactly when~$F$ is Archimedean.
\end{cor}

\begin{proof}
An Archimedean ordered field embeds in~$\RR$. Otherwise choose~$0<t<1/n$ for all positive integers~$n$. The elements~$t$ and~$1/n-t$ are nonzero squares. Their images under a unital map into~$L^0$ would be strictly positive almost everywhere. Intersecting these countably many conull sets gives a contradiction.
\end{proof}

\subsection{A complete lattice with representable countable subalgebras}

Corollary~\ref{c:logic} used an uncountable family of disjoint atoms. The measurable scalar criterion gives a different obstruction, even at height three. Recall that a lattice of finite height with bounds is complete. Among finite joins from any family, one of maximal height dominates every member and is therefore the supremum. The dual argument gives infima.

\begin{prop}\label{p:local}
There is a complete modular orthomodular lattice of height three which has no Hilbert representation although each of its countable subalgebras embeds into~$\CL(\CC^3)$.
\end{prop}

\begin{proof}
We construct a field for which each countable collection of scalar conditions permits a real value of~$t$, but the whole collection excludes every probability distribution for~$t$.

Let~$\mathcal F$ consist of all nonempty closed nowhere dense subsets of~$[0,1]$, and choose a countable dense subset~$D_C$ of each~$C\in\mathcal F$. Start with the rational function field over~$\RR$ on independent variables~$t$ and~$y_C$ for~$C\in\mathcal F$. In an algebraic closure adjoin the roots
\begin{equation*}
 \sqrt t,\qquad \sqrt{1-t},\qquad
 \sqrt{(t-q)^2-y_C^2}\qquad(C\in\mathcal F,\ q\in D_C)
\end{equation*}
to obtain~$F$. The nonzero variable~$y_C$ will keep~$t$ a positive distance from~$C$.

Fix a countable subfield and choose one expression for each of its elements. Only countably many indices~$C$ and real constants occur. Include these constants and all the corresponding~$D_C$ in a countable subfield~$k\subseteq\RR$. Our chosen subfield lies in the extension of~$k$ generated by~$t$, the selected variables~$y_C$ and the selected roots. It suffices to embed this smaller extension into~$\RR$.

By the Baire category theorem choose~$r\in(0,1)$ outside all the selected~$C$ and transcendental over~$k$. Set~$t=r$ and choose the values of the selected~$y_C$ successively in~$(0,\dist(r,C))$, each transcendental over the countable field generated by~$k,r$ and the previous values. This embeds the rational function field over~$k$ on those variables into~$\RR$. All required radicands are positive. Adjoin the roots successively, extending the embedding at each step. A root already in the domain has its image fixed, and otherwise its quadratic polynomial is irreducible there and has a real root. Thus every countable subfield embeds into~$\RR$, and~$F$ is formally real since a sum-of-squares identity uses only finitely many elements.

Suppose~$F$ embeds into a real~$L^0$. Each real constant is fixed almost everywhere, by comparison with rational numbers using positive squares. Let~$f$ be the image of~$t$ and~$g_C$ that of~$y_C$. We have~$0<f<1$ almost everywhere. For each fixed~$C$, countably many inequalities give
\begin{equation*}
 0<|g_C|\le\inf_{q\in D_C}|f-q|=\dist(f,C)
       \qquad\text{almost everywhere}\,.
\end{equation*}
Here~$g_C$ is a unit. The law of~$f$ therefore vanishes on every~$C\in\mathcal F$. In particular it has no atoms. Cover a countable dense set in~$[0,1]$ by open neighbourhoods of total measure less than~$1/2$ for this law. Their complement is closed, nowhere dense and of positive measure, a contradiction.

By Theorem~\ref{t:field}, $\LL_3(F)$ has no representation. For a countable subalgebra choose a basis for each of its subspaces. The entries lie in a countable subfield. Spans, intersections and orthocomplements of subspaces defined over that subfield are computed there by finite linear systems. A real embedding of the subfield thus gives the required three-dimensional representation.
\end{proof}

\section{Countable lattices and analytic completeness}\label{s:analytic}

We now ask how hard it is to recognize a representable countable lattice when every finitely generated subalgebra already has a model in a fixed finite dimension. Code a countably infinite lattice by its operation tables on~$\NN=\{0,1,\ldots\}$, with the product topology on the discrete entries. The orthomodular lattice axioms define a Borel subspace. Write~$\boldsig$ for the class of analytic sets. We use Borel reductions, and in this section the reductions from trees will in fact be continuous. The set of trees~$T\subseteq\NN^{<\omega}$ with an infinite branch is complete analytic~\cite[Theorem~27.1]{Kec}. We write~$[T]$ for the set of branches.

\begin{thm}\label{t:analytic}
The set of countable orthomodular lattice tables in~$\rep$ is~$\boldsig$-complete. For every finite~$d\ge3$, embeddability into~$\CL(\CC^d)$ is also~$\boldsig$-complete. For either problem the reduction can be made to take values in modular lattices of height~$d$ all of whose finitely generated subalgebras embed into~$\CL(\CC^d)$.
\end{thm}

Corollary~\ref{c:lp} gives the analytic upper bound for unrestricted targets. Membership of a finite node is Borel in the tables, and existence of a branch is an existential quantifier over sequences of integers. For fixed~$d$ quantify instead a sequence of projection matrices. The meet is a Borel operation by~\eqref{e:strong}, and the conditions on all table entries and on injectivity are Borel.

For the lower bound we make a real value of one indeterminate encode an infinite branch. We must leave enough freedom along \emph{each} branch to obtain a transcendental value, even for a tree with a unique branch.

\subsection{Coding a branch by a real embedding}

Starting with~$I_\varnothing=(0,1)$, for~$I_s=(a,b)$ and~$j\in\NN$ put
\begin{equation*}
 I_{s^\frown j}=\big(a+(b-a)2^{-j-1},\,a+(b-a)2^{-j}\big)\,.
\end{equation*}
The children have disjoint interiors, rational endpoints and at most half the length of the parent. They cover it except for rational subdivision points. Let~$\pi$ apply~$j\mapsto\lfloor j/2\rfloor$ entrywise to finite or infinite sequences. Thus every digit of a branch has two possible codes.

Write~$I_s=(a_s,b_s)$. In a fixed algebraic closure of~$\QQ(t)$ choose once and for all the roots appearing in
\begin{equation}\label{e:FT}
 F_T=\QQ(t)\Big(\sqrt t,\sqrt{1-t},\,
   \sqrt{(t-a_s)(t-b_s)}\ :\ s\ne\varnothing,\ \pi(s)\notin T\Big)\,.
\end{equation}
The first two roots are always included. The remaining roots exclude the open intervals corresponding to forbidden nodes.

\begin{lem}\label{l:branch}
Every finitely generated subfield of~$F_T$ embeds into~$\RR$, and
\begin{equation}\label{e:branch}
 F_T\hookrightarrow\RR\qquad\Longleftrightarrow\qquad[T]\ne\varnothing\,.
\end{equation}
\end{lem}

\begin{proof}
Any finite list of elements lies in the extension of~$\QQ(t)$ generated by finitely many of the displayed radicals. Since~$a_s>0$ for nonempty~$s$, any sufficiently small positive transcendental value of~$t$ makes those radicands positive. Substitution extends across the quadratic adjunctions one at a time as in Proposition~\ref{p:local}. In particular~$F_T$ is formally real.

Under any real embedding the image~$r$ of~$t$ is transcendental and belongs to~$(0,1)$. At each level it belongs to a unique child interval, since it misses all rational endpoints. No such interval can be forbidden, for its radicand would be negative. Thus every nonempty prefix of the digit sequence maps under~$\pi$ into~$T$. Prefix closure supplies the empty node as well, so the projected sequence is a branch.

Conversely, let~$b\in[T]$. For even~$i$ take digit~$2b_i+1$. For odd~$i$ choose either~$2b_i$ or~$2b_i+1$ independently. The nested closed intervals have lengths tending to zero and determine a unique point. It is strictly inside every chosen open interval, since the next step raises its left endpoint and a later nonzero digit lowers its right endpoint. Distinct choices therefore give distinct points. Among these continuum many points choose a transcendental~$r$. No forbidden interval contains~$r$, and no rational endpoint equals~$r$. All radicands in~\eqref{e:FT} are positive there, so substitution extends successively to the whole countable field.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{t:analytic}]
For a fixed~$d\ge3$ send~$T$ to~$\LL_d(F_T)$. By Corollary~\ref{c:dimfield} and~\eqref{e:branch}, we obtain the equivalences
\begin{equation*}
 [T]\ne\varnothing
 \ \Longleftrightarrow\ F_T\hookrightarrow\RR
 \ \Longleftrightarrow\ \LL_d(F_T)\in\rep
 \ \Longleftrightarrow\ [\mathscr P(\LL_d(F_T))]\ne\varnothing\,.
\end{equation*}
The final step is Corollary~\ref{c:lp}. Each branch of~$T$ permits a transcendental real specialization after a choice of auxiliary digits. A branch of~$\mathscr P(\LL_d(F_T))$ specifies decay exponents. If either exists, dimension~$d$ suffices. The entries of bases of any finite list of subspaces generate a subfield embeddable in~$\RR$. All lattice terms in the list are computed over this same subfield. This gives the assertion about finitely generated subalgebras.

To check continuity, use the single countable ambient field generated by all the roots in~\eqref{e:FT} as~$T$ varies, with the discrete topology. For each nonempty~$s$ use the chosen root when~$\pi(s)\notin T$ and zero otherwise. This choice depends on one bit of~$T$. Enumerate field terms in these values, the two mandatory roots, $t$ and the rationals, setting the inverse of zero to zero for enumeration. Each term has locally constant value.

Enumerate matrices with~$d$ rows and finitely many columns of such terms. Use Gaussian elimination to give each column space its canonical code and retain first occurrences. Since there are infinitely many distinct subspaces, a specified entry of the resulting enumeration is found after a finite search at every input. The same holds for the index of any operation result. Each output table entry thus depends locally on finitely many bits of~$T$.
\end{proof}

Dimension three is the first fixed dimension where this complexity occurs. A countably infinite lattice cannot embed in dimension one. In dimension two it embeds exactly when it has height two, a Borel condition. Indeed, the complementary pairs of atoms can be assigned distinct pairs of perpendicular lines.

\begin{cor}\label{c:rank}
On countable tables no~$L_{\omega_1,\omega}$ sentence defines~$\rep$. The ranks of the well-founded trees from Corollary~\ref{c:lp} on negative instances are unbounded in~$\omega_1$.
\end{cor}

\begin{proof}
Satisfaction of any fixed~$L_{\omega_1,\omega}$ sentence is Borel, by induction on formulas. For any fixed countable ordinal the condition that the root survives that many deletion steps is also Borel, by induction on the ordinal. A countable bound on the ranks would thus make~$\rep$ Borel, contrary to Theorem~\ref{t:analytic}.
\end{proof}

For a concrete negative instance take~$T=\{\varnothing\}$ and~$d=3$. All finitely generated subalgebras have three-dimensional models, yet the entire countable lattice has no Hilbert representation. It is already complete by finite height. Thus the obstruction persists even when the lattice itself supplies all countable joins, unlike the obstruction to embedding in any~$\sigma$-complete orthomodular lattice exhibited by Higuchi~\cite{Hig}.

\section{Three generators}\label{s:gen}

The construction in Section~\ref{s:analytic} bounds the height. We now bound the number of generators instead. Harding showed that every countable orthomodular lattice embeds in a three-generated one~\cite[Theorem~6.1]{Hard}. For a reduction we need more. We must preserve modularity and ensure that extending a positive instance introduces no new obstruction to Hilbert representation. Herrmann's three-generated modular ortholattice~\cite[p.~241]{Herr81} has no embedding in a countably complete modular ortholattice. Our construction puts every instance, positive or negative, inside a complete one.

\begin{thm}\label{t:gen}
Under Borel reductions, membership in~$\rep$ is~$\boldsig$-complete on countably infinite modular orthomodular lattices generated by three elements. Every lattice produced by the reduction embeds in a complete modular orthomodular lattice.
\end{thm}

For a countable formally real field~$F$ we shall construct a three-generated lattice~$A_F$ containing~$\LL_3(F)$. A weighted cyclic shift stores the elements of~$F$. Two other subspaces supply the coordinate axes needed to read the weights by lattice operations. The shifts have increasing sizes, so we first specify a metric in which each fixed lattice term passes to the limit.

\subsection{The dimension metric}

At level~$n\ge0$ put~$m=2^n$ and write~$F^{3m}=V_1\oplus V_2\oplus V_3$ with~$V_i=F^m$. Embed~$\LL_{3m}(F)$ into the next level by sending~$X$ to two independent copies of~$X$, placing the two copies of each~$V_i$ together. Thus a matrix on one coordinate space becomes~$A\oplus A$ on the doubled space. These embeddings preserve
\begin{equation*}
 r(X)=\frac{\dim X}{3m},\qquad
 \rho(X,Y)=r(X\vee Y)-r(X\wedge Y)\,.
\end{equation*}
The dimension formula gives~$\rho(X,Y)=r(X)+r(Y)-2r(X\wedge Y)$. The triangle inequality follows from~$r(X\wedge Z)\ge r(X\wedge Y)+r(Y\wedge Z)-r(Y)$. Joining with a fixed space is nonexpanding on comparable pairs by the dimension formula, and on arbitrary pairs by passing through their meet. Orthocomplementation is isometric, so meeting with a fixed space is nonexpanding as well.

Let~$\mathcal D_F$ be the metric completion of the union, as in the dimension construction of continuous geometry~\cite{vN}. The lattice operations extend continuously. The equational forms of modularity and orthomodularity persist, so~$\mathcal D_F$ is a modular orthomodular lattice. The initial level is an isometric copy of~$\LL_3(F)$.

In fact~$\mathcal D_F$ is complete as a lattice. The identity~$\rho(X,Y)=r(X\vee Y)-r(X\wedge Y)$ extends by continuity with~$r(X)=\rho(X,0)$. In particular~$\rho(X,Y)=r(Y)-r(X)$ whenever~$X\le Y$. Consider the net of finite joins of a family, and let~$s$ be the supremum of their dimensions. Once a finite join has dimension greater than~$s-\epsilon$, any two later joins have meet of dimension greater than~$s-\epsilon$ and join of dimension at most~$s$. The net is therefore Cauchy. The limit is the least upper bound, as the order relation is closed. Orthocomplements give arbitrary meets.

\begin{lem}\label{l:completion}
If~$F$ embeds into~$\RR$, then~$\mathcal D_F$ has a Hilbert representation.
\end{lem}

\begin{proof}
Extend scalars to~$\CC$ at each level and take orthogonal projection matrices. The inclusion of~$M_{3\cdot2^n}(\CC)$ into the next matrix algebra is~$A\mapsto U(A\oplus A)U^*$, where the permutation matrix~$U$ groups the two copies of each axis. This inclusion preserves normalized trace and doubles the range of each projection in the prescribed order. Complete their union for the trace inner product~$\ip{x}{y}=\tau(x^*y)$ and let the union act by left multiplication. Each operator is bounded by the matrix norm. The weak operator closure~$\mathcal M$ of this algebra is a von Neumann algebra with a faithful normal tracial state given by the vector of the identity. Indeed, the trace identity extends by separate weak continuity, normality follows from the vector formula, and commuting right multiplications send the identity vector to a dense subspace, so this vector is separating.

For projections~$p,q\in\mathcal M$, the right and left support projections of~$(1-p)q$ are~$q-(p\wedge q)$ and~$(p\vee q)-p$, respectively. The first follows by computing the kernel on~$\ran q$, the second by closing the projection of~$\ran q$ onto~$(\ran p)^\perp$. Polar decomposition therefore gives
\begin{equation*}
 \tau(p\vee q)-\tau(p)=\tau(q)-\tau(p\wedge q)\,.
\end{equation*}
Thus~$\rho(p,q)=\tau(p\vee q)-\tau(p\wedge q)$ is a metric with the same continuity estimates as above. Meets in~$\mathcal M$ are ambient Hilbert meets by~\eqref{e:strong} and strong closure. Within each finite matrix algebra the powers in~\eqref{e:strong} converge even in norm, so the finite-level embeddings preserve meets under left multiplication and are isometric.

To see that this projection metric is complete, pass from a Cauchy sequence to a subsequence~$(p_j)$ of summable successive distances. Put~$e_l=\bigwedge_{j\ge l}p_j$ and~$f_l=\bigvee_{j\ge l}p_j$. Adding~$p_{j+1}$ to a finite tail ending at~$p_j$ increases the trace of its join by at most~$\tau(p_{j+1})-\tau(p_j\wedge p_{j+1})$. The trace of its meet decreases by at most~$\tau(p_j)-\tau(p_j\wedge p_{j+1})$, by the dual inequality. Summing and using normality gives
\begin{equation*}
 \tau(f_l-e_l)\le\sum_{j\ge l}\rho(p_j,p_{j+1})\longrightarrow0\,.
\end{equation*}
The increasing~$e_l$ and decreasing~$f_l$ have the same limit by faithfulness. This projection and every~$p_j$ with~$j\ge l$ lie between~$e_l$ and~$f_l$, so their distance is at most~$\tau(f_l-e_l)$. The original sequence converges to that projection. The finite-level embeddings now extend isometrically to~$\mathcal D_F$, preserving all finitary operations by continuity.
\end{proof}

\subsection{A weighted shift and its graph}

For~$i\ne j$ let~$\Gamma_{ij}(A)$ be the graph of~$A:F^m\to F^m$ in positions~$i,j$ with the remaining coordinate zero. Choose an enumeration~$(g_j)_{j\ge0}$ of~$F\setminus\{0,1,-1\}$. Index the basis by~$0\le x<m$ and let~$S_ne_x=e_{x+1\bmod m}$. For positive~$x$ write~$\nu_2(x)$ for the exponent of~$2$ in~$x$. Set
\begin{equation}\label{e:weights}
 w_n(x)=
 \begin{cases}
 g_j & x\ne0,\ \nu_2(x)=2j+1,\\
 1 & x=0\text{ or }\nu_2(x)\text{ is even},
 \end{cases}
 \qquad T_n=S_n\operatorname{diag}(w_n)\,.
\end{equation}
Using only odd valuations leaves every even valuation unweighted. These alternating levels will identify the locations of the weights from the graph itself.

Our three elements are the limits of
\begin{equation}\label{e:generators}
 V_1,\qquad \Gamma_{12}(T_n),\qquad
 \Delta=\{(x,x,x):x\in F^m\}\,.
\end{equation}
The first and last are compatible with doubling. On doubling, the weight diagonal changes only possibly at index~$m$, since~$\nu_2(x+m)=\nu_2(x)$ for~$0<x<m$. The new shift differs from~$S_n\oplus S_n$ by rank one, as the two changed columns of the difference are negatives of each other. Hence~$\rank(T_{n+1}-(T_n\oplus T_n))\le2$. Since two graphs meet on the kernel of the difference, at size~$m$ we have
\begin{equation*}
 \rho(\Gamma_{ij}(A),\Gamma_{ij}(B))=\frac{2\rank(A-B)}{3m}\,.
\end{equation*}
The successive graph distances are at most~$2/(3\cdot2^n)$ and hence summable. Define~$A_F$ to be the subalgebra of~$\mathcal D_F$ generated by the three limits in~\eqref{e:generators}.

\paragraph{Graph arithmetic.}
We describe lattice terms that work at every finite level. Since~$T=T_n$ is invertible,
\begin{equation*}
 V_3=(V_1\vee\Gamma_{12}(T))^\perp,\qquad V_2=(V_1\vee V_3)^\perp\,.
\end{equation*}
Projecting~$\Delta$ onto each coordinate plane by~\eqref{e:close} gives all identity graphs. Taking the relative orthocomplement in the plane gives the negative identity graph.

For distinct~$i,j,k$, the term~$(\Gamma_{ij}(A)\vee\Gamma_{jk}(-I))\wedge(V_i\vee V_k)$ transfers the output to~$k$ by cancelling the~$j$ coordinate. Using~$I$ instead of~$-I$ changes its sign. Joining with~$\Gamma_{ik}(-I)$ and eliminating~$i$ transfers the input to~$k$. These operations make either sign and every ordered position available. The resulting terms implement multiplication and addition through the identities
\begin{align*}
 \Gamma_{13}(BA)&=(\Gamma_{12}(A)\vee\Gamma_{23}(-B))\wedge(V_1\vee V_3)\,,\\
 Z&=(\Gamma_{12}(A)\vee V_3)\wedge(\Gamma_{13}(B)\vee V_2)\,,\\
 \Gamma_{12}(A+B)&=(Z\vee\Gamma_{23}(-I))\wedge(V_1\vee V_2)\,.
\end{align*}
For addition, $Z$ consists of the triples~$(x,Ax,Bx)$, so cancellation of the last coordinate adds~$Bx$ to~$Ax$. These formulas use only fixed lattice terms. Their values on the limits are the metric limits of their values at the finite levels.

\subsection{Recovering the scalars}

\begin{lem}\label{l:decode}
The algebra~$A_F$ contains the initial copy of~$\LL_3(F)$ and has infinite height.
\end{lem}

\begin{proof}
Reading~$\Gamma_{12}(T)$ backwards gives~$\Gamma_{21}(T^{-1})$. The orthogonal complement of~$\Gamma_{12}(T)$ in the coordinate plane is~$\Gamma_{21}(-T^{\mathsf T})$. Graph arithmetic therefore gives the diagonal
\begin{equation*}
 W=T^{\mathsf T}T=\operatorname{diag}(w_n(x)^2)\,.
\end{equation*}
In what follows, obtaining a matrix means obtaining its graph by a lattice term. For diagonal matrices, conjugation by~$T$ is cyclic translation since the weights commute with every diagonal.

Let~$M$ be the indicator diagonal of the nonzero indices with odd valuation. The kernel~$K_0'=\Gamma_{12}(W-I)\wedge V_1$ consists of the coordinates on which~$M$ vanishes, since~$g_j\ne\pm1$. We can thus form
\begin{equation*}
 \Gamma_{12}(M)=K_0'\vee
 \big(\Gamma_{12}(I)\wedge((V_1\wedge (K_0')^\perp)\vee V_2)\big)\,.
\end{equation*}
This gives the zero graph on the kernel and the identity graph on its perpendicular space in~$V_1$.

Write~$P_k$ for the indicator diagonal of the multiples of~$2^k$, including zero. Starting from~$P_0=I$, fix~$k$ and put~$h=2^{k+1}$. For~$n\ge k+2$ the recursion is
\begin{equation}\label{e:mask}
 E_k=\begin{cases}P_k M& k\text{ even},\\ P_k(I-M)& k\text{ odd},\end{cases}
 \quad E'_k=T^h E_k T^{-h},\quad
 P_{k+1}=E_k+E'_k-E_kE'_k\,.
\end{equation}
Indeed, $E_k$ is supported on multiples of~$h$ and contains every index of valuation~$k+1$. For any multiple~$x$ of~$h$ put~$y=(x-h)\bmod m$, choosing~$0\le y<m$. Since~$m/h$ is even, exactly one of~$x/h$ and~$y/h$ is odd. The corresponding index is nonzero and has valuation~$k+1$. Hence the two supports cover every multiple of~$h$, including zero, without assigning a valuation to zero. This proves~\eqref{e:mask} by induction.

Now~$P_k-P_{k+1}$ singles out one residue class modulo~$h$. For~$k=2j+1$ the diagonal~$W$ is constant equal to~$g_j^2$ on that class. Translating it over the full set of residues gives
\begin{equation}\label{e:recover}
 \sum_{r=0}^{h-1} T^r W(P_k-P_{k+1})T^{-r}=g_j^2 I\,.
\end{equation}
For example, the first weight occupies~$x\equiv2\pmod4$, so its four translates recover~$g_0^2I$. For each fixed~$j$ the term is independent of~$n$ and is exact at every sufficiently high level. Its limit therefore gives the constant graph of~$g_j^2I$. The axes and identity graphs already supply~$0$ and~$1$. Since~$1/4=(1/2)^2$ and~$a=((a+1)^2-(a-1)^2)/4$, all scalar graphs belong to~$A_F$.

The amplified line through~$(1,a,b)$ is~$(\Gamma_{12}(aI)\vee V_3)\wedge(\Gamma_{13}(bI)\vee V_2)$. Permuting positions gives every line, and finite joins give the initial lattice. Finally, the terms~$\Gamma_{12}(I-P_k)\wedge V_1$ form a descending chain of normalized dimensions~$1/(3\cdot2^k)$, as is seen at every sufficiently high level. Thus the chain is strict.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:gen}]
For~$F=F_T$, Lemma~\ref{l:decode} and Corollary~\ref{c:dimfield} imply that representability of~$A_F$ forces~$F\hookrightarrow\RR$. Conversely, Lemma~\ref{l:completion} gives a representation whenever~$F\hookrightarrow\RR$. By~\eqref{e:branch} the positive instances are exactly the trees with a branch.

Enumerate~$F_T$ as in Section~\ref{s:analytic}, retaining first occurrences and omitting~$0,1,-1$ to obtain the sequence in~\eqref{e:weights}. For a fixed lattice term~$u$ its level values~$u_n$ are computed by finite-dimensional linear algebra over~$F_T$ and depend locally on finitely many bits of~$T$. If~$b(u)$ counts occurrences of the middle generator, nonexpansion in each argument gives
\begin{equation*}
 \rho(u_n,u_\infty)\le b(u)\sum_{j\ge n}\frac{2}{3\cdot2^j}
     =\frac{4b(u)}{3\cdot2^n}\,.
\end{equation*}
Thus the distance between any two term limits is a uniform limit of continuous functions of~$T$. For each pair of terms, equality of their limits is therefore a closed condition on~$T$. Enumerate the terms as~$u_0,u_1,\ldots$ and retain~$u_j$ exactly when~$\rho(u_{i,\infty},u_{j,\infty})>0$ for all~$i<j$. Infinitely many values occur by Lemma~\ref{l:decode}. Finding the next retained term and looking up an operation result are countable searches with Borel tests, so every table entry is Borel. This is the required Borel reduction. The ambient lattice~$\mathcal D_F$ is complete for every~$T$.

On countable tables, generation by a triple is Borel by enumeration of triples and terms. Modularity is also Borel. The analytic upper bound follows from Theorem~\ref{t:analytic}.
\end{proof}

The generator bound is sharp. The free orthomodular lattice on two generators has~$96$ elements~\cite[p.~171]{Hard}, so no infinite example can be generated by two elements. The three generators here yield an infinite strict chain even in positive instances. In particular these instances require infinite-dimensional targets. The reduction produces operation tables and makes no assertion about finite presentations.

\section{Finite tables and target dimension}\label{s:finite}

For a finite lattice one can read off all possible finite target dimensions from its structure. The distinction between finite and unrestricted dimension also has a formulation in terms of the rate of decay in~\eqref{e:decay}.

\begin{prop}\label{p:finite}
A finite orthomodular lattice embeds into a finite-dimensional Hilbert lattice if and only if it is modular. Its least possible target dimension is then its height, measured in strict steps.
\end{prop}

\begin{proof}
Modularity is inherited from a finite-dimensional target. Conversely, the finite modular ortholattice structure theorem, as recalled in the proof of~\cite[Fact~6.4]{Herr}, decomposes the lattice into a direct product of two-element factors and height-two modular ortholattices. A two-element factor uses one coordinate. In a height-two factor the atoms come in complementary pairs. Assign each pair a distinct pair of perpendicular complex lines in~$\CC^2$. Any two different lines have zero intersection and span the plane. Taking orthogonal sums of the factor representations uses the sum of the heights, which equals the height of the product. No smaller dimension can accommodate a longest strict chain.
\end{proof}

\begin{cor}[All finite dimensions]\label{c:dimensions}
After splitting each four-element Boolean factor, write the finite modular orthomodular lattice as
\begin{equation*}
 L\cong 2^s\times\prod_{i=1}^r\mathrm{MO}_{n_i},\qquad n_i\ge2\,,
\end{equation*}
where~$\mathrm{MO}_{n}$ has height two with~$n$ complementary pairs of atoms. If~$s>0$, every dimension~$d\ge s+2r$ occurs. If~$s=0$, exactly the even dimensions~$d\ge2r$ occur.
\end{cor}

\begin{proof}
The tops of the individual factors form an orthogonal partition of unity. Within the summand for a height-two factor, the dimensions of any two distinct atom images sum to the dimension of that summand. Since there are at least three atoms, comparison forces their dimensions to be equal. The summand therefore has positive even dimension. Repeating the plane representation realizes every such dimension, and a two-element factor can use any positive dimension.
\end{proof}

\begin{prop}[Uniform decay]\label{p:uniform}
A finite orthomodular lattice is modular if and only if it has an admissible function~$m$ positive on all nonzero letters and a constant~$0\le r<1$ such that
\begin{equation}\label{e:uniform}
 m\big(w^*(aba)^n w\big)\le r^n
 \qquad(a\wedge b=0,\ w\in W,\ n\ge1)\,.
\end{equation}
\end{prop}

\begin{proof}
Use Proposition~\ref{p:finite} and a representation in dimension~$d$. The function~$m(w)=\operatorname{Re}\operatorname{Tr}(P_w)/d$ is the average of the vector moments of an orthonormal basis. It is positive on nonzero letters. By~\eqref{e:strong} a zero-meet pair has no eigenvalue~$1$ for~$P_aP_bP_a$. In finite dimension the norm is therefore less than one. Taking the maximum over finitely many such pairs gives~$r$ in~\eqref{e:uniform}, since~$\|P_w\|\le1$.

Conversely, take the cyclic representation of~$m$ from Theorem~\ref{t:word}. For~$T=P_aP_bP_a$ with~$a\wedge b=0$, let~$E$ be its spectral measure. For~$r<s\le1$ we have
\begin{equation*}
 s^n\|E([s,1])P_w\xi\|^2\le\ip{P_w\xi}{T^nP_w\xi}\le r^n\,.
\end{equation*}
Letting~$n$ tend to infinity and using density gives~$E([s,1])=0$. Thus~$T\le rI$. For~$x\in\ran P_a$ and~$y\in\ran P_b$, this gives~$\|P_bx\|\le\sqrt r\,\|x\|$ and hence
\begin{equation*}
 \|x+y\|^2\ge(1-\sqrt r)(\|x\|^2+\|y\|^2)\,.
\end{equation*}
The addition map is bounded below, so its range is closed. For a general pair put~$d=a\wedge b$ and~$u=a\wedge d^\perp$. Then~$u\wedge b=0$ and~$\ran P_a+\ran P_b=\ran P_u+\ran P_b$. All binary joins in the representation are therefore algebraic sums. The modular law for vector subspaces applies.
\end{proof}

For an arbitrary orthomodular lattice, the existence of an admissible function positive on every nonzero letter and satisfying~\eqref{e:uniform} still implies modularity. Finiteness entered only in constructing the uniform bound. For the private atoms of disjoint edges in Section~\ref{s:atomic}, the sum of the two ranges is never closed. The same estimate forces~$\|P_xP_yP_x\|=1$ in every representation, although the powers converge strongly to zero. Thus a uniform exponential bound would exclude these finite examples.

\paragraph{Decision problems.}
Modularity is a finite test on triples. For a specified finite~$d$, one can also use real quantifier elimination on~$d\times d$ projection matrices. Require~$P_a=P_a^*=P_a^2$, preservation of the bounds and complements, injectivity and, for every vector~$v$,
\begin{equation*}
 P_{a\wedge b}v=v\quad\Longleftrightarrow\quad
             P_av=v\ \text{ and }\ P_bv=v\,.
\end{equation*}
Real and imaginary coordinates give polynomial conditions. De Morgan duality supplies the joins.

For unrestricted targets Theorem~\ref{t:private} gives a finite sufficient test. There is also a necessary test using strong order determination~\cite[Section~5]{HW}. For each~$a\nleq b$ maximize~$1-s(b)$ over functions~$s:L\to[0,1]$ satisfying~$s(a)=s(1)=1$, $s(0)=0$ and~$s(x\vee y)=s(x)+s(y)$ for~$x\perp y$. A representation gives a unit vector in the image of~$a$ outside the image of~$b$, so this rational linear program must be feasible with positive optimum.

The identity problem~\cite{Sun} asks whether two terms agree under every assignment. A representation requires one assignment that simultaneously preserves an entire operation table and separates distinct elements.

Even for a finite table, Corollary~\ref{c:lp} uses infinitely many words and unbounded exponents. It gives an effective analytic upper bound on finite input codes. The reductions of Sections~\ref{s:analytic} and~\ref{s:gen} produce infinite tables. Fritz's undecidability theorem for finite hypergraph projection relations~\cite[Corollary~11]{FritzQ}, also discussed in~\cite[Theorem~3.1]{Fritz}, concerns presentations which need not specify all binary meets or define finite lattices. The remaining question is whether an algorithm can decide, from a finite orthomodular lattice table, whether it embeds into some Hilbert lattice without a dimension bound.

\end{document}